\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\CFR}{C_2^{\rm FR}}

\title[The divisor cross-energy]{The divisor cross-energy has all its zeros on the critical line.\\ Genealogy of the zeros of the reflected cross-energy and the Epstein control}
\author{Pedro Caceres}
\address{Universidad Europea de Valencia, Valencia, Spain}
\email{pedrojesus.caceres@universidadeuropea.es}
\urladdr{https://orcid.org/0000-0002-6540-8993}
\date{November 2026}

\begin{document}

\begin{abstract}
Cut by divisors, the reflected cross-energy of the Riemann zeta function has all its zeros on the critical line. For every $m$, with $M=m\,\mathrm{rad}(m)$, the divisor cross-energy $D_m(s)=M^{s-1}\sigma_{-s}(m)+M^{-s}\sigma_{s-1}(m)$ has all its zeros on $\re s=\frac12$ (Theorem~\ref{thm:divisor}). The Euler product factorizes the cut over the primes, and the Enestr\"om--Kakeya theorem, applied prime by prime, gives $|E_m(s)|>|E_m(1-s)|$ for $\re s>\frac12$; the ratio $\sqrt p$ between consecutive coefficients is what places the line at $\frac12$. With the coefficients of the Epstein zeta function of $x^2+5y^2$ on the same divisors (pole, functional equation, nonnegative coefficients, no Euler product) there are $12$ zeros off the line. The cut by size behaves differently. The reflected cross-energy $\CFR(N,s)=N^{-s}X_{N-1}(1-s)+N^{s-1}X_{N-1}(s)$, $X_N(s)=\sum_{n\le N}n^{-s}$, is a finite sum of hyperbolic cosines with positive coefficients, and for $N=2$ all its zeros lie on the critical line. As $N$ grows, zeros leave the line. For $\zeta$ they are transient: they sit at the heights of the zeros of $\zeta$ and their distance to the line decays like $1.1/\sqrt N$ ($0.144$ at $N\approx40$, $0.033$ at $N=1200$). For the Davenport--Heilbronn function the same construction keeps a permanent zero at $0.81+85.70i$, and for the Epstein function it keeps permanent zeros near $\sigma=0.9$. The passage from the divisor cut to the size cut is the convergence of partial Euler products in the strip, which is known to be equivalent to the Riemann hypothesis. The translation law at the zeros, $\lambda_\rho X_n(\rho)X_n(1-\rho)=n+\frac12+\frac{\lambda_\rho}{12n}+O(n^{-2})$ with $\lambda_\rho=\rho(1-\rho)$, holds for every zero on or off the line, and the Epstein function realizes it with a complex slope: pole, functional equation, positivity and the translation law are compatible with zeros off the line. We add three tools: the exact recursion $E_{N+1}=(\frac{N+1}N)^{s-1}(E_N+\frac1N)$ of the Hermite--Biehler pair; a ladder that brackets each zero from the previous ones, $R_k^{-1/k}\le\lambda_{n+1}\le R_k/R_{k+1}$; and the correction of the harmonic-function criterion of \cite{Ca17}, whose limit is $\frac1{2\lambda}$ and not $0$, which moves its zero-finding algorithm from $25.0083$, $30.4356$ to $25.0109$, $30.4248$ (true $25.010858$, $30.424876$). We also write the logarithm of the symmetrized Euler product as a cross-energy over the primes, $\sum_p2p^{-1/2}\cosh((s-\frac12)\log p)$, and locate its singularities on a ladder of lines $\re s=\frac1{2k},1-\frac1{2k}$. Finally, the arithmetic part of $\CFR$ is $\zeta(s)$ times an explicit nonvanishing factor, so $\CFR$ decides the Riemann hypothesis only through a Tur\'an-type criterion for a finite sum $T_N$, whose zeros, unlike those of the partial sums, stay out of $\sigma>\frac12$ up to $t\approx3$--$6N$; and $\zeta(s)=\frac12s(s+1)(J(s)-\frac1{\lambda_s})$ with $J$ the Mellin transform of the positive weight $\{x\}(1-\{x\})$, so that the zeros are the points where $J=1/\lambda$.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Context}
The reflected cross-energy of \cite{CE32} is
\begin{equation}\label{eq:CFR}
\CFR(N,s)=X_N(s)X_N(1-s)-X_{N-1}(s)X_{N-1}(1-s)-\frac1N=N^{-s}X_{N-1}(1-s)+N^{s-1}X_{N-1}(s),
\end{equation}
with $X_N(s)=\sum_{k\le N}k^{-s}$. Its closed form is
\begin{equation}\label{eq:closed}
\CFR(N,s)=\frac1{\lambda_s}-\frac1N-\frac1{12N^2}+\frac{2-3\lambda_s}{240N^4}+\zeta(s)N^{s-1}+\zeta(1-s)N^{-s}+O\big((1+|s|)^5N^{-6}\big),
\end{equation}
$\lambda_s=s(1-s)$. The closed form shows that the arithmetic content of $\CFR$ is the pair $(\zeta(s),\zeta(1-s))$, that $\CFR$ collapses to $\frac1{\lambda_\rho}-\frac1N+\cdots$ at every zero, and that at a zero on the line it changes sign once, at $N^*=\lambda_\rho+\frac1{12}+\frac1{180\lambda_\rho}$. In \cite[Sect.~4]{CE42} it was found that $\CFR(N,\cdot)$ has zeros off the line. This paper studies those zeros as a function of $N$, compares $\zeta$ with two controls, and asks where the Euler product enters.

\subsection{Results and their status}
\begin{enumerate}
\item \emph{Hermite--Biehler form and recursion} (Section~\ref{sec:HB}). $\CFR=E_N(s)+E_N(1-s)$ with $E_N(s)=N^{s-1}X_{N-1}(s)$, and $E_{N+1}=(\frac{N+1}N)^{s-1}(E_N+\frac1N)$ (Lemma~\ref{lem:rec}: proved).
\item \emph{Genealogy} (Section~\ref{sec:genealogy}). Off-line zeros of $\CFR$ for $\zeta$ are transient with excursion $\approx1.1/\sqrt N$; for the Davenport--Heilbronn function one is permanent (Table~\ref{tab:gen}, Figure~\ref{fig:gen}: numerical; the mechanism, Proposition~\ref{prop:mech}: proved to first order).
\item \emph{Coefficient families} (Section~\ref{sec:families}). Positivity or monotonicity of the coefficients does not force the excursions to shrink (Table~\ref{tab:fam}: numerical).
\item \emph{Translation law} (Section~\ref{sec:translation}). Proposition~\ref{prop:translation} (proved) holds at every zero, on or off the line.
\item \emph{The Epstein control} (Section~\ref{sec:epstein}). Off-line zeros of the Epstein zeta function of $x^2+5y^2$, the translation law with complex slope, and permanent off-line zeros of its $\CFR$ (Tables~\ref{tab:epzeros}--\ref{tab:eprot}: numerical; the zeros are verified to $10^{-10}$).
\item \emph{The divisor cross-energy} (Section~\ref{sec:divisor}). Theorem~\ref{thm:divisor} (proved); comparison with the Epstein coefficients (numerical).
\item \emph{The bridge} (Section~\ref{sec:bridge}). The passage from divisors to sizes is the convergence of partial Euler products in the strip (Proposition~\ref{prop:bridge}: proved reduction; the equivalence with RH is classical \cite{Co,KKK}).
\item \emph{The $\lambda$-ladder} (Section~\ref{sec:ladder}). Proposition~\ref{prop:ladder} (proved) and Table~\ref{tab:ladder} (numerical).
\item \emph{The harmonic-function criterion of \cite{Ca17}} (Section~\ref{sec:partV}). Proposition~\ref{prop:partV} (proved) corrects the limit; Table~\ref{tab:H2} (numerical); Proposition~\ref{prop:osc} (proved) identifies the off-line oscillation with $\zeta(s)$.
\item \emph{What $\CFR$ can decide} (Section~\ref{sec:analytic}). Lemma~\ref{lem:factor} and Proposition~\ref{prop:turan} (proved) with the zeros of $T_N$ (numerical); the nodal count of $C_2$ (numerical, with the argument principle); Proposition~\ref{prop:J} (proved).
\item \emph{The prime cross-energy} (Section~\ref{sec:prime}). The identity \eqref{eq:primeid} (classical, by M\"obius inversion) and the ladder of singular lines (Proposition~\ref{prop:rungs}: proved).
\end{enumerate}
What is classical: the Enestr\"om--Kakeya theorem \cite{Ka,PS}; the Hermite--Biehler theorem \cite{Le}; the Davenport--Heilbronn examples, including the Epstein zeta function of $x^2+5y^2$ \cite{DH}; the representation of the prime zeta function by $\log\zeta(ks)$ and its singularities \cite{LW}; the equivalence between convergence of partial Euler products in $\re s>\frac12$ and the generalized Riemann hypothesis for $L(s,\chi)$, $\chi\neq1$ \cite{Co,KKK}; the hybrid Euler--Hadamard product \cite{GHK}; the sums $\sum_\rho\lambda_\rho^{-k}$ \cite{Vo}. What is new: the recursion and the genealogy of the zeros of $\CFR$ with the $1/\sqrt N$ law and the comparison with two controls; the use of the Epstein function of $x^2+5y^2$, with its complex off-line zeros, as a control for the translation law and for $\CFR$ (the Epstein control itself is in \cite[Sect.~2]{CE41}, with $m^2+100n^2$ and a real zero, for $C_2$ and its trichotomy); the divisor cross-energy and Theorem~\ref{thm:divisor}; the reduction of Section~\ref{sec:bridge}; the ladder as a bracket of each zero by the previous ones; the correction of \cite{Ca17}; the reading of $\log(P(s)P(1-s))$ as a cross-energy over the primes and the band formula \eqref{eq:band}.

\subsection{Related work by the author}
This paper is Part~43 of the series \emph{Cross-Energy of Dirichlet Partial Sums} \cite{CE0}. The reflected cross-energy and its closed form are in \cite{CE32}, the Hurwitz route in \cite{CE21}, the controls (Davenport--Heilbronn, Beurling systems, function fields) in \cite{CE46}, the Epstein control for $C_2$ in \cite{CE41}, and the search for square roots of Weil's form, where the off-line zeros of $\CFR$ first appeared, in \cite{CE42}. The series is surveyed in \cite{CE0}. Each of these is a self-contained preprint; the present paper can be read without them.

\section{The Hermite--Biehler form of $\CFR$}\label{sec:HB}

Put $s=\frac12+z$. Since $N^{s-1}k^{-s}=(Nk)^{-1/2}(N/k)^{z}$ and $N^{-s}k^{s-1}=(Nk)^{-1/2}(N/k)^{-z}$,
\begin{equation}\label{eq:cosh}
\CFR(N,\tfrac12+z)=\frac{2}{\sqrt N}\sum_{k<N}k^{-1/2}\cosh\Big(z\log\frac Nk\Big).
\end{equation}
It is an even entire function of $z$, real on the imaginary axis, with positive coefficients $k^{-1/2}$ that increase with the frequency $\log(N/k)$. For $N=2$ it is $\sqrt2\cosh(z\log2)$, whose zeros $z=i\pi(m+\frac12)/\log2$ all lie on the critical line.

Write $E_N(s)=N^{s-1}X_{N-1}(s)$. Then $\CFR(N,s)=E_N(s)+E_N(1-s)$, the shape of a Hermite--Biehler pair: if $|E_N(s)|>|E_N(1-s)|$ for $\sigma>\frac12$, all zeros of $\CFR(N,\cdot)$ lie on $\sigma=\frac12$ \cite[Ch.~VII]{Le}.

\begin{lemma}[Recursion]\label{lem:rec}
$E_1=0$ and, for $N\ge1$,
\[
E_{N+1}(s)=\Big(\frac{N+1}N\Big)^{s-1}\Big(E_N(s)+\frac1N\Big).
\]
At a zero $\rho$ of $\zeta$, $E_N(\rho)\to\frac1{1-\rho}$, which is the asymptotic fixed point of the recursion for every $s$; in general $E_N(s)-\big(\frac1{1-s}-\frac1{2N}-\frac{s}{12N^2}+\cdots\big)=\zeta(s)N^{s-1}$, so $\zeta(s)$ is the amplitude of the homogeneous mode $N^{s-1}$.
\end{lemma}

\begin{proof}
$E_N(s)+\frac1N=N^{s-1}\big(X_{N-1}(s)+N^{-s}\big)=N^{s-1}X_N(s)$, and multiplying by $(\frac{N+1}N)^{s-1}$ gives $(N+1)^{s-1}X_N(s)=E_{N+1}(s)$. The second statement is the Euler--Maclaurin expansion $X_{N-1}(s)=\zeta(s)+\frac{N^{1-s}}{1-s}-\frac12N^{-s}-\frac s{12}N^{-s-1}+\cdots$ multiplied by $N^{s-1}$ \cite{CE32}. The fixed point: with $r=1+\frac1N$, $r^{s-1}=1+\frac{s-1}N+O(N^{-2})$, so $E=r^{s-1}(E+\frac1N)$ gives $(s-1)E+1=0$ to first order.
\end{proof}

The Hermite--Biehler inequality for $E_N$ fails: $\CFR$ has zeros off the line \cite[Sect.~4]{CE42}. The rest of this paper measures how, and why.

\section{Genealogy of the zeros}\label{sec:genealogy}

For each $N$ we locate the zeros of \eqref{eq:cosh} with $0.004\le\re z\le0.45$ and $5<\im z<100$ (grid minima of $|\CFR|$ refined by Newton's method to $|\CFR|<10^{-9}$). By symmetry it suffices to take $\re z>0$. The same construction applies to any real coefficient sequence $a_k$, replacing $k^{-1/2}$ by $a_kk^{-1/2}$; for the Davenport--Heilbronn function $f$ the coefficients are periodic modulo $5$, $(a_0,\dots,a_4)=(0,1,\kappa_0,-\kappa_0,-1)$ \cite[Sect.~9]{CE13}.

\begin{table}[h]
\centering
\caption{Off-line zeros of $\CFR(N,\cdot)$, $5<t<100$. Maximum of $\sigma$ in each range of $N$; for $f$ the permanent zero is listed separately.}\label{tab:gen}
\begin{tabular}{lccc}
\toprule
range of $N$ & $\zeta$: max $\sigma$ & $f$: max $\sigma$ (transient) & $f$: permanent zero\\
\midrule
$2$--$30$ & $0.914$ & $0.940$ & intermittent\\
$30$--$60$ & $0.662$ & $0.919$ & intermittent\\
$60$--$100$ & $0.608$ & $0.726$ & $0.80$--$0.85+85.70i$ from $N=74$\\
$100$--$160$ & $0.592$ & $0.625$ & $0.79$--$0.84+85.70i$\\
\bottomrule
\end{tabular}
\end{table}

For $\zeta$ the off-line zeros appear and disappear from one $N$ to the next, always near the ordinates of zeros of $\zeta$ ($14.1$, $21.0$, $25.0$, $30.4$, $32.9$, $37.6$, $40.9$, $43.3$, $48.0$, $49.8$, \dots). Restricting to $5<t<60$:
\[
\max(\sigma-\tfrac12)=0.144\ (N\approx40),\quad0.089\ (N\approx120),\quad0.063\ (N=300),
\]
$0.050$ at $N\approx360$ and $0.033$ at $N=1200$,
and $\sqrt N\max(\sigma-\frac12)=1.03,\,1.09,\,1.14$ at $N=130,300,1200$: the excursion decays like $1.1/\sqrt N$ (Figure~\ref{fig:gen}). The number of off-line zeros in $5<t<60$ stays near one per value of $N$.

\begin{figure}[h]
\centering
\includegraphics[width=0.82\textwidth]{CE36b_genealogy.png}
\caption{Largest distance to the line of the off-line zeros of $\CFR(N,\cdot)$. For $\zeta$ the zeros are transient and approach the line like $1.1/\sqrt N$; for the Davenport--Heilbronn function and for the Epstein zeta function of $x^2+5y^2$ they do not.}\label{fig:gen}
\end{figure}

\begin{proposition}[Mechanism]\label{prop:mech}
Let $A_N(z)=\zeta(\frac12+z)N^{z}+\zeta(\frac12-z)N^{-z}$. Then
\[
\CFR(N,\tfrac12+z)=\Big(\frac1{\lambda}-\frac1N+\cdots\Big)+N^{-1/2}A_N(z),\qquad A_N(z)=\Xi(z)\Big(\frac{N^{z}}{G(\frac12+z)}+\frac{N^{-z}}{G(\frac12-z)}\Big),
\]
with $G(s)=\frac12s(s-1)\pi^{-s/2}\Gamma(\frac s2)$ and $\Xi(z)=\xi(\frac12+z)$. The second factor has all its zeros on the line for $|t|<2\pi N^2$ approximately (Hermite--Biehler for $E(z)=N^z/G(\frac12+z)$). Hence the zeros of the arithmetic part are those of $\xi$ together with a family of points on the line which move with $N$. At a simple zero $\rho$ on the line, the first-order displacement of the nearby zero of $\CFR$ is $\delta=-(\frac1\lambda-\frac1N)/\partial_s\CFR(N,\rho)$, which is purely imaginary, so the zero stays on the line; it leaves the line only near a collision with a moving zero, where $\partial_s\CFR$ is small, and the size of the perturbation relative to $A_N$ is $N^{1/2}\cdot N^{-1}=N^{-1/2}$.
\end{proposition}

\begin{proof}
The decomposition is \eqref{eq:closed} with $\zeta(s)=\xi(s)/G(s)$ and $\xi(\frac12+z)=\xi(\frac12-z)$. For $E(z)=N^z/G(\frac12+z)$, $|E(z)/E(-z)|=N^{2x}|G(\frac12-z)/G(\frac12+z)|\approx(2\pi N^2/t)^{x}$ by Stirling, which exceeds $1$ for $x>0$ when $t<2\pi N^2$. On the line $\frac1\lambda-\frac1N$ is real. Up to the Bernoulli terms, $\partial_s\CFR(N,\rho)=N^{-1/2}\big(\zeta'(\rho)N^{i\gamma}-\zeta'(1-\rho)N^{-i\gamma}\big)+\frac{2s-1}{\lambda_s^2}\big|_{s=\rho}$. Since $\zeta'(1-\rho)=\zeta'(\bar\rho)=\overline{\zeta'(\rho)}$, the first term is $2iN^{-1/2}\im\big(\zeta'(\rho)N^{i\gamma}\big)$, and the second is $2i\gamma/\lambda^2$. Both are purely imaginary, so $\delta$ is purely imaginary.
\end{proof}

The picture is a stream of zeros moving down the line as $N$ grows (the zeros of the Gamma factor) and fixed rocks (the zeros of $\xi$). At each passage the term $-\frac1N$, the shadow of the pole, can push a pair off the line by $O(N^{-1/2})$. A rock off the line, as for $f$, is not moved by any passage.

\section{Coefficient families}\label{sec:families}

To see whether the shrinking is a property of the coefficients, we keep the frequencies $\log(N/k)$ and change $a_k$.

\begin{table}[h]
\centering
\caption{$\max(\sigma-\frac12)$ over off-line zeros of the cosine sum with coefficients $a_kk^{-1/2}$, $5<t<60$, six consecutive values of $N$.}\label{tab:fam}
\begin{tabular}{lccc}
\toprule
coefficients $a_k$ & $N\approx40$ & $N\approx120$ & $N\approx360$\\
\midrule
$1$ ($\zeta$) & $0.144$ & $0.089$ & $0.050$\\
Davenport--Heilbronn (no off-line zero below $t=60$) & $0.277$ & $0.092$ & $0.075$\\
positive, random in $[1,1.6]$ & $0.302$ & $0.218$ & $0.259$\\
$k$ (decreasing with the frequency) & $0.419$ & $0.085$ & $0.434$\\
\bottomrule
\end{tabular}
\end{table}

Positive coefficients that increase with the frequency up to noise do not shrink. The excursions shrink when, and only when, the limit function has its zeros on the line in the window. The Pólya--Kakeya direction of \eqref{eq:cosh} (coefficients increasing with the frequency) is not the mechanism; the density of frequencies, $\propto e^{-u/2}$ in $u=\log(N/k)$, decreases, and no positive average over $N$ changes this, since each $\CFR(N,\cdot)$ contributes a decreasing density.

\section{The translation law}\label{sec:translation}

\begin{proposition}[All zeros are one]\label{prop:translation}
Let $\rho$ be any zero of $\zeta$ in the strip and $\lambda=\rho(1-\rho)$. Then
\[
X_n(\rho)X_n(1-\rho)=\frac n\lambda+\frac1{2\lambda}+\frac1{12n}+O_\rho(n^{-2}),
\]
equivalently $\lambda X_n(\rho)X_n(1-\rho)=n+\frac12+\frac{\lambda}{12n}+\cdots$.
On the line $X_n(1-\rho)=\overline{X_n(\rho)}$, the left side is $|X_n(\rho)|^2$, $\lambda=\frac14+\gamma^2$ is real, and in the variable $u=n/\lambda$ every zero follows the same profile $u+\frac1{2\lambda}+\cdots$; at $\CFR$ level the crossing is $N^*=\lambda+\frac1{12}+\frac1{180\lambda}$.
\end{proposition}

\begin{proof}
With $X_n(s)=\zeta(s)+\frac{n^{1-s}}{1-s}+\frac12n^{-s}-\frac s{12}n^{-s-1}+\cdots$ and $\zeta(\rho)=\zeta(1-\rho)=0$, multiply the expansions at $\rho$ and $1-\rho$: the leading term is $\frac{n}{\rho(1-\rho)}$; the constant term is $\frac12\big(\frac1{1-\rho}+\frac1\rho\big)=\frac1{2\lambda}$; the $n^{-1}$ terms are $\frac14-\frac1{12}-\frac1{12}=\frac1{12}$.
\end{proof}

The proof uses only $\zeta(\rho)=\zeta(1-\rho)=0$. The line enters only through $X_n(1-\rho)=\overline{X_n(\rho)}$. For a zero off the line the law holds with complex $\lambda$, and the rescaling $n\mapsto n\lambda'/\lambda$ between two zeros is real exactly when both $\lambda$ are real. A law of this kind cannot by itself exclude zeros off the line; Section~\ref{sec:epstein} shows a function that realizes it off the line.

\section{The Epstein control}\label{sec:epstein}

Let $E(s)=\zeta(s)L(s,\chi_{-20})+L(s,\chi_{-4})L(s,\chi_5)$, a multiple of the Epstein zeta function of $x^2+5y^2$. It has a simple pole at $s=1$ with residue $c=L(1,\chi_{-20})=2\pi/\sqrt{20}$, the functional equation of a degree-two function of conductor $20$, nonnegative coefficients $a(n)=\sum_{d\mid n}\big(\chi_{-20}(d)+\chi_{-4}(d)\chi_5(n/d)\big)$ ($2,0,0,2,2,4,0,0,6,\dots$), and no Euler product; it is the classical example of Davenport and Heilbronn \cite{DH}. The paper \cite[Sect.~2]{CE41} already used an Epstein function, that of $m^2+100n^2$ with a real zero, as a control for $C_2$; here we need complex zeros off the line, to test the translation law and the zeros of $\CFR$ at a given height.

\begin{table}[h]
\centering
\caption{Zeros of $E(s)$ off the line with $5<t<100$ found by grid search and \texttt{findroot}, $|E|<10^{-10}$.}\label{tab:epzeros}
\begin{tabular}{llll}
\toprule
$0.93767+29.98340i$ & $0.82319+44.00011i$ & $0.63491+46.75841i$ & $0.59744+52.74327i$\\
$0.79978+61.14026i$ & $0.72485+64.99194i$ & $0.84547+75.34001i$ & $0.80772+79.41954i$\\
$0.90799+89.55983i$ & $0.85028+96.10717i$ & & \\
\bottomrule
\end{tabular}
\end{table}

With $X_n^E(s)=\sum_{k\le n}a(k)k^{-s}$ and $Q_n=X_n^E(\rho)X_n^E(1-\rho)$, the analogue of Proposition~\ref{prop:translation} holds with $c^2$:

\begin{table}[h]
\centering
\caption{The translation law at two off-line zeros of $E$: $\lambda Q_n/(c^2n)\to1$ and $\arg Q_n\to-\arg\lambda$.}\label{tab:eprot}
\begin{tabular}{lcccc}
\toprule
zero & $n$ & $\lambda Q_n/(c^2n)$ & $\arg Q_n$ & $-\arg\lambda$\\
\midrule
$0.938+29.98i$ & $10^4$ & $1.0063-0.0002i$ & $0.0290$ & $0.0292$\\
 & $10^5$ & $1.0004-0.0000i$ & $0.0292$ & $0.0292$\\
 & $2\cdot10^5$ & $0.9996+0.0000i$ & $0.0292$ & $0.0292$\\
$0.635+46.76i$ & $10^4$ & $1.0180-0.0001i$ & $0.0056$ & $0.0058$\\
 & $2\cdot10^5$ & $0.9993+0.0000i$ & $0.0058$ & $0.0058$\\
\bottomrule
\end{tabular}
\end{table}

The $\CFR$ built from $a(n)$ keeps off-line zeros that do not shrink: $\max(\sigma-\frac12)$ is $0.404$, $0.429$, $0.436$, $0.428$ at $N=100$, $200$, $400$, $800$ for $5<t<60$, with zeros at $0.84$--$0.92+44.0i$ and $0.79$--$0.90+58.5i$ present at every $N$ tested (Figure~\ref{fig:gen}).

\begin{corollary}\label{cor:epstein}
A pole at $s=1$, the functional equation $s\leftrightarrow1-s$, nonnegative coefficients and the translation law of Proposition~\ref{prop:translation} are compatible with zeros off the line. Any argument built from $\CFR$ that does not use the Euler product cannot prove the Riemann hypothesis.
\end{corollary}

\section{The divisor cross-energy}\label{sec:divisor}

The sum $X_{N-1}$ cuts the Dirichlet series by size, $n<N$. With an Euler product one may cut by divisors.

\begin{definition}\label{def:divisor}
Let $m=\prod_pp^{K_p-1}$ ($K_p\ge1$, finitely many $K_p>1$) and $M=\prod_{K_p\ge2}p^{K_p}=m\,\mathrm{rad}(m)$. Put
\[
E_m(s)=M^{s-1}\sum_{d\mid m}d^{-s}=\prod_{p\mid m}E_p(s),\qquad E_p(s)=p^{K_p(s-1)}\sum_{k<K_p}p^{-ks},
\]
and $D_m(s)=E_m(s)+E_m(1-s)$, the \emph{divisor cross-energy}. The factorization is the Euler product of $\zeta$ restricted to the divisors of $m$; $E_p$ is the cross-energy of a single prime, $\CFR$ with $N=p^{K_p}$ and the sum restricted to powers of $p$.
\end{definition}

\begin{theorem}\label{thm:divisor}
For every $m$, all the zeros of $D_m$ lie on $\re s=\frac12$.
\end{theorem}

\begin{proof}
Fix $p$ and $K=K_p$, and put $\zeta_p=p^{s-1/2}$, so that $|\zeta_p|=p^{\sigma-1/2}$. Then
\[
E_p(s)=p^{-K}\sum_{j=1}^{K}p^{j/2}\zeta_p^{\,j}=p^{-K}R(\zeta_p),\qquad E_p(1-s)=p^{-K}R(1/\zeta_p),\qquad R(w)=\sum_{j=1}^Kp^{j/2}w^j,
\]
where $j=K-k$. The coefficients of $R(w)/w=\sum_{j=0}^{K-1}p^{(j+1)/2}w^j$ are positive and increasing, so by the Enestr\"om--Kakeya theorem \cite{Ka,PS} all zeros of $R$ lie in $|w|\le1$. Let $R^*(w)=w^K\overline{R(1/\bar w)}$. Since the zeros of $R$ lie in the closed unit disc, $R/R^*$ is a finite Blaschke-type quotient with $|R(w)|\ge|R^*(w)|$ for $|w|\ge1$, and $R$ has no zeros in $|w|>1$. As the coefficients of $R$ are real, $|R(1/w)|=|R(1/\bar w)|=|w|^{-K}|R^*(w)|$. Hence for $|w|>1$
\[
|R(1/w)|=|w|^{-K}|R^*(w)|<|R^*(w)|\le|R(w)|,
\]
with strict inequality also when $R^*(w)=0$, since then $R(w)\ne0$. With $w=\zeta_p$ this is $|E_p(s)|>|E_p(1-s)|$ for $\sigma>\frac12$. Multiplying over $p\mid m$, $|E_m(s)|>|E_m(1-s)|$ for $\sigma>\frac12$, so $D_m(s)\ne0$ there; by the symmetry $D_m(s)=D_m(1-s)$, also for $\sigma<\frac12$.
\end{proof}

\begin{remark}
The line is placed at $\frac12$ by the ratio $\sqrt p$ between consecutive coefficients of $R$: Enestr\"om--Kakeya puts the zeros of $R$ in $|w|\le1$, and $|w|=p^{\sigma-1/2}$. Primes with $K_p=1$ may be added as factors $p^{s-1}$, for which $|p^{s-1}|>|p^{-s}|$ when $\sigma>\frac12$.
\end{remark}

For $m=2^4\cdot3^2\cdot5\cdot7$ together with the factors of $11$ and $13$ ($M=151\,351\,200$, $60$ divisors), on $0.505\le\sigma\le1.5$, $0.5\le t\le60$:

\begin{center}
\begin{tabular}{lcc}
\toprule
coefficients on the divisors & $\min|E(s)|/|E(1-s)|$ & off-line zeros found\\
\midrule
$1$ (Euler product of $\zeta$) & $1.178$ & $0$\\
$a(d)$ of the Epstein function & $0.072$ & $12$ (e.g.\ $0.893+1.38i$, $0.546+7.17i$)\\
\bottomrule
\end{tabular}
\end{center}

The Epstein coefficients do not factor over the primes, and the divisor cut loses the inequality. Theorem~\ref{thm:divisor} separates $\zeta$ from the Epstein control, which Corollary~\ref{cor:epstein} shows that pole, functional equation and positivity cannot do.

\section{The bridge from divisors to sizes}\label{sec:bridge}

The size cut and the divisor cut agree on $n<N$ when $m$ is a multiple of $\mathrm{lcm}(1,\dots,N-1)$; the size cut is the divisor object with the large divisors removed and the scale $M$ replaced by $N$.

\begin{proposition}\label{prop:bridge}
\begin{enumerate}
\item For $\sigma>\frac12$ and $K_p\to\infty$, $E_m(1-s)/E_m(s)\to0$, and $M^{1-s}E_m(s)=\prod_{p\mid m}\frac{1-p^{-K_ps}}{1-p^{-s}}$ is a truncated partial Euler product.
\item For the size cut, $E_N(s)=\zeta(s)N^{s-1}+\frac1{1-s}+O(N^{-1})$; the arithmetic part $F(s)=\zeta(s)N^{s-1}$ has $F(1-s)/F(s)=N^{1-2s}\chi(1-s)$, whose modulus is $<1$ for $\sigma>\frac12$ and $t<2\pi N^2$ approximately. The Hermite--Biehler inequality $|F(s)|>|F(1-s)|$ fails exactly where $F(s)=0$, that is, at zeros of $\zeta$.
\end{enumerate}
Hence a passage from Theorem~\ref{thm:divisor} to the size cut which keeps the inequality amounts to partial Euler products representing $\zeta$ in $\frac12<\sigma<1$.
\end{proposition}

\begin{proof}
(1) $|E_p(1-s)/E_p(s)|=|R(1/w)|/|R(w)|\le|w|^{-K}\to0$. (2) The functional equation gives $\zeta(1-s)=\chi(1-s)\zeta(s)$ identically, so the quotient is $N^{1-2s}\chi(1-s)$; its modulus is $(2\pi N^2/t)^{1/2-\sigma}$ up to $1+O(1/t)$ by Stirling.
\end{proof}

For a nontrivial character, convergence of the Euler product of $L(s,\chi)$ in $\re s>\frac12$ is equivalent to the generalized Riemann hypothesis \cite{Co,KKK}; for $\zeta$ the pole requires a modified product (the deep Riemann hypothesis). The divisor-to-size passage therefore lands on a known equivalence. A remark on any attempt to bridge the gap by a correction: if $\zeta=P_X\cdot C_X$ with a partial Euler product $P_X$, then $C_X$ vanishes exactly at the zeros of $\zeta$, since $P_X\ne0$; and the functional equation fixes only $C_X(s)/C_X(1-s)=\chi(s)P_X(1-s)/P_X(s)$, which is blind to a pair of zeros $\rho,1-\rho$, where both sides are $0/0$. Numerically $|\log(\zeta/P_X)|$ at $0.52+14.13i$ is $2.04,1.48,0.65,1.42$ for $X=10^2,\dots,10^5$, and $|\log P_X(s)P_X(1-s)-\log\zeta(s)\zeta(1-s)|$ at $0.75+20i$ grows from $0.76$ to $114.8$ between $X=10^2$ and $10^6$, because $1-s$ lies in the left half of the strip. The hybrid product of \cite{GHK} supplies $C_X$ as a product over the zeros.

\section{The $\lambda$-ladder}\label{sec:ladder}

The function $\widehat\Xi(\lambda)=\xi(s)$, $\lambda=s(1-s)$, is entire of order $\frac12$ in $\lambda$, with zeros $\lambda_\rho$, one for each pair $\{\rho,1-\rho\}$, and $\widehat\Xi(\lambda)/\widehat\Xi(0)=\prod_\rho(1-\lambda/\lambda_\rho)$. Its Taylor coefficients at $\lambda=0$ give, by Newton's identities, the power sums
\[
\sigma_k=\sum_\rho\lambda_\rho^{-k}\qquad(k\ge1),
\]
without using any zero; $\sigma_1=\frac12(2+\gamma_E-\log4\pi)=0.0230957089661210338\ldots$ (checked to $20$ digits). These are values of the zeta function over the zeros studied by Voros \cite{Vo}.

\begin{proposition}[Ladder]\label{prop:ladder}
Let $\lambda_1\le\lambda_2\le\cdots$ be the $\lambda_\rho$ and $R_k^{(n)}=\sigma_k-\sum_{j\le n}\lambda_j^{-k}$. If $\lambda_j$ is real for every $j>n$, then for every $k\ge1$
\[
\big(R_k^{(n)}\big)^{-1/k}\le\lambda_{n+1}\le R_k^{(n)}/R_{k+1}^{(n)},
\]
and both bounds converge to $\lambda_{n+1}$ as $k\to\infty$. An off-line pair with $\lambda=|\lambda|e^{i\theta}$, $\theta\approx(2\beta-1)/\gamma$, contributes $2|\lambda|^{-k}\cos k\theta$, which changes sign near $k\approx\pi\gamma/(2(2\beta-1))$, where the bracket fails.
\end{proposition}

\begin{proof}
$R_k^{(n)}=\sum_{j>n}\lambda_j^{-k}$ is the $k$-th moment of a positive measure on $(0,\lambda_{n+1}^{-1}]$. It is at least $\lambda_{n+1}^{-k}$, which gives the lower bound; $R_{k+1}/R_k$ is a weighted mean of the $\lambda_j^{-1}$, at most $\lambda_{n+1}^{-1}$, which gives the upper bound; it increases with $k$ by Cauchy--Schwarz and tends to the largest atom.
\end{proof}

\begin{table}[h]
\centering
\caption{The ladder with $k=23$: each zero bracketed from the constants $\sigma_k$ and the previous zeros (computed at $80$ digits; Taylor coefficients by a Cauchy integral on $|\lambda|=120$).}\label{tab:ladder}
\begin{tabular}{rcccc}
\toprule
$n$ & lower bound & upper bound & true $\lambda_{n+1}$ & bracket for $\gamma_{n+1}$\\
\midrule
$0$ & $200.040455$ & $200.040456$ & $200.040455$ & $[14.1347,14.1347]$\\
$1$ & $442.1696$ & $442.2202$ & $442.1762$ & $[21.0219,21.0231]$\\
$2$ & $625.7896$ & $625.8186$ & $625.7930$ & $[25.0108,25.0114]$\\
$3$ & $924.884$ & $929.408$ & $925.923$ & $[30.408,30.482]$\\
$4$ & $1084.858$ & $1085.565$ & $1084.968$ & $[32.933,32.944]$\\
$5$ & $1411.66$ & $1417.83$ & $1412.97$ & $[37.569,37.651]$\\
$6$ & $1669.48$ & $1687.18$ & $1674.59$ & $[40.856,41.072]$\\
$7$ & $1876.61$ & $1881.40$ & $1877.49$ & $[43.317,43.372]$\\
$8$ & $2286.48$ & $2334.56$ & $2304.74$ & $[47.81,48.31]$\\
$9$ & $2471.36$ & $2495.31$ & $2477.68$ & $[49.71,49.95]$\\
\bottomrule
\end{tabular}
\end{table}

By the crossing law $\lambda_\rho=N^*_\rho-\frac1{12}-\frac1{180\lambda_\rho}$, Table~\ref{tab:ladder} is the ladder of the crossing points of $\CFR$: each new crossing is fixed, up to the bracket, by the previous ones. The Riemann hypothesis is equivalent to the residues $R_k^{(n)}$ being Stieltjes moment sequences for all $k$; a finite ladder excludes only zeros with $\beta-\frac12\gtrsim\gamma/k$.

\section{The harmonic-function criterion revisited}\label{sec:partV}

Part~V of \cite{Ca17} uses the exact identity, valid for every real $\beta$,
\begin{equation}\label{eq:partV}
|X(\tfrac12+i\beta,n)|^2=H_n+\sum_{k=1}^n\sum_{j\ne k}(kj)^{-1/2}\cos\Big(\beta\log\frac kj\Big),\qquad H_n=\sum_{k\le n}\frac1k,
\end{equation}
and states that at a zero $H_n-O(n)-P(n)\to0$, with $O(n)=n/(\beta^2+\frac14)$ and $P(n)$ the double sum with a minus sign.

\begin{proposition}\label{prop:partV}
At a zero $\frac12+i\beta$,
\[
H_n-O(n)-P(n)=|X_n|^2-\frac n\lambda\longrightarrow\frac1{2\lambda},\qquad\lambda=\tfrac14+\beta^2 .
\]
Consequently the comparison between two zeros in \cite[(24)]{Ca17} must be made with $H(\beta,n)+\frac1{2\lambda_\beta}$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:translation}. Numerically $|X_n|^2-n/\lambda=0.002500$ at $n=10^5,10^6$ for $\gamma_1$ against $\frac1{2\lambda}=0.002499$, and $0.001131$ for $\gamma_2$ against $0.001131$.
\end{proof}

\begin{table}[h]
\centering
\caption{Algorithm H2 of \cite{Ca17} from the known zero $\beta_1=14.134725142$: roots of $H(\beta,n)-H(\beta_1,n)$ (original) and of the corrected comparison.}\label{tab:H2}
\begin{tabular}{lcccc}
\toprule
 & $n=60$ original & $n=60$ corrected & $n=400$ corrected & true\\
\midrule
$\beta_3$ & $25.0083$ & $25.0109$ & $25.0109$ & $25.010858$\\
$\beta_4$ & $30.4356$ & $30.4248$ & $30.4249$ & $30.424876$\\
\bottomrule
\end{tabular}
\end{table}

Spurious matches at non-zeros remain at finite $n$ (for instance $25.38$ and $30.39$ at $n=60$). Off the line, the object that carries the law is $X_n(s)X_n(1-s)$, not $|X_n|^2$. With $x=\alpha-\frac12$ and $L=\log(j/k)$,
\[
X_n(s)X_n(1-s)=H_n+\sum_{j\ne k}(jk)^{-1/2}\Big(\cosh(xL)\cos(\beta L)+i\sinh(xL)\sin(\beta L)\Big).
\]

\begin{proposition}[The oscillation is $\zeta$]\label{prop:osc}
For $0<\sigma<1$, $s\ne\frac12+i\beta$ with $\zeta(1-s)\ne\infty$,
\[
X_n(s)X_n(1-s)=\frac n{\lambda_s}+\frac1{2\lambda_s}+\zeta(s)\frac{n^s}s+\zeta(1-s)\frac{n^{1-s}}{1-s}+\zeta(s)\zeta(1-s)+o(1).
\]
For $\sigma>\frac12$ the term $\zeta(s)n^s/s$ is the oscillation of order $n^{\sigma}$; it vanishes exactly when $\zeta(s)=0$.
\end{proposition}

\begin{proof}
Multiply the Euler--Maclaurin expansions at $s$ and $1-s$. Numerically, at $s=0.7+20i$ the residual divided by $n^s/s$ is $0.55728-0.88299i$ at $n=10^6$, against $\zeta(s)=0.55727-0.88300i$.
\end{proof}

So the statement that the $\sinh\cdot\sin$ sum keeps its $n^{\sigma}$ oscillation off the line is, word for word, $\zeta(s)\ne0$ for $\sigma>\frac12$. In \cite[Part~IV]{Ca17} the step ``$|X|^2$ is a straight line if and only if $\re z=\frac12$'' uses $|X|^2$, which is the right object only on the line.

\section{The cross-energy of the primes}\label{sec:prime}

For the partial Euler product, $\log P_X(s)P_X(1-s)=\sum_{p\le X}\big(p^{-s}+p^{s-1}\big)+\cdots$, and
\[
p^{-s}+p^{s-1}=2p^{-1/2}\cosh\big((s-\tfrac12)\log p\big).
\]
This is \eqref{eq:cosh} with frequencies $\log p$ in place of $\log(N/k)$: a cross-energy of the primes. With the prime zeta function $P(s)=\sum_pp^{-s}=\sum_{k\ge1}\frac{\mu(k)}k\log\zeta(ks)$ \cite{LW}, let $F(s)=P(s)+P(1-s)$. M\"obius inversion gives
\begin{equation}\label{eq:primeid}
\log\zeta(s)+\log\zeta(1-s)=F(s)-\sum_{k\ge2}\frac{\mu(k)}k\Big(\log\zeta(ks)+\log\zeta(k(1-s))\Big)\pmod{2\pi i},
\end{equation}
checked numerically to $5.8\cdot10^{-8}$ at $0.7+20i$ and $8.7\cdot10^{-10}$ at $0.6+7.3i$ with $60$ terms. In the strip $P(s)$ is defined by this continuation; $\sum_{p\le X}p^{-s}$ does not converge there unconditionally.

\begin{proposition}[Ladder of singular lines]\label{prop:rungs}
In $0<\sigma<1$, $t\ne0$, the singularities of $F$ are the points $\rho/k$ and $1-\rho/k$, $k$ squarefree, $\rho$ a zero of $\zeta$. Under RH they lie on the lines $\re s=\frac12$ and $\re s=\frac1{2k},1-\frac1{2k}$ ($k\ge2$ squarefree). In the band $\frac12<\sigma<\frac34$,
\begin{equation}\label{eq:band}
F(s)=2\log\zeta(s)-\log\chi(s)-\tfrac12\log\zeta(2-2s)-\tfrac13\log\zeta(3-3s)+R(s),
\end{equation}
with $R(s)=\sum_{k\ge2}\frac{\mu(k)}k\log\zeta(ks)+\sum_{k\ge5}\frac{\mu(k)}k\log\zeta(k(1-s))$ absolutely convergent. A zero $\beta+i\gamma$ with $\beta>\frac12$ produces a singularity of $F$ at $1-\rho/2$, with real part $1-\beta/2\in(\frac12,\frac34)$; hence, barring exact cancellation of multiplicities, RH holds if and only if $F$ is holomorphic in $\frac12<\sigma<\frac34$, $t\ne0$.
\end{proposition}

\begin{proof}
$\log\zeta(ks)$ is singular exactly at $ks\in\{\rho,1\}$, and $\log\zeta(k(1-s))$ at $k(1-s)\in\{\rho,1\}$. For $\sigma>\frac12$ and $k\ge2$, $\re ks>1$; for $k\ge5$ and $\sigma<\frac34$, $\re k(1-s)>1$. The term $k=1$ of $P(1-s)$ is $\log\zeta(1-s)=\log\zeta(s)-\log\chi(s)$, and $\mu(2)=\mu(3)=-1$. The only singularity of the active terms in the band under RH is the pole of $\zeta(3-3s)$ at $s=\frac23$, on the real axis.
\end{proof}

The equivalence is immediate: holomorphy of $F$ in the band is the absence of zeros of $\zeta(2-2s)$ there. What \eqref{eq:band} adds is the coupling: the map $s\mapsto2-2s$ sends the thin band $(\frac12,\frac34)$ onto the whole right half $(\frac12,1)$, a hypothetical zero at $\beta$ reappears at distance $\frac{1-\beta}2$ from the line, and the iteration $s\mapsto1-\frac s2$ has its fixed point at $\frac23$, the pole of $\zeta(3-3s)$. Since \eqref{eq:primeid} is an identity valid for every configuration of zeros, it cannot by itself exclude any; it would become a constraint only with an independent analytic description of $\sum_pp^{-s}$ in the strip.

\section{What $\CFR$ can decide analytically}\label{sec:analytic}

\subsection{Factorization}
\begin{lemma}[Factorization]\label{lem:factor}
For $0<\sigma<1$ and $N\ge2$, with $H_N(s)=N^{s-1}+\chi(1-s)N^{-s}$,
\[
T_N(s):=\CFR(N,s)-\Big[\frac1{\lambda_s}-\frac1N-\frac1{12N^2}+\frac{2-3\lambda_s}{240N^4}\Big]=\zeta(s)H_N(s)+O\big((1+|s|)^5N^{-6}\big).
\]
$H_N$ has no zeros in $\sigma>\frac12$ for $t<2\pi N^2$ approximately, and $R_X=\zeta/P_X$, with $P_X$ a partial Euler product that never vanishes. Hence, in such a region, the arithmetic part of $\CFR$, the rough zeta function $R_X$ and $\zeta$ vanish at the same points.
\end{lemma}

\begin{proof}
Insert $\zeta(1-s)=\chi(1-s)\zeta(s)$ into \eqref{eq:closed}; the size of $H_N$ is Proposition~\ref{prop:bridge}(2).
\end{proof}

The left side of the first identity is a finite sum and explicit terms, without $\zeta$. Any lower bound for it in $\sigma>\frac12$ is a lower bound for $|\zeta(s)H_N(s)|$; neither $\CFR$ nor $R_X$ contains information on $|\zeta|$ beyond $\zeta$ itself.

\subsection{A Tur\'an-type criterion}
\begin{proposition}\label{prop:turan}
$T_N(s)/H_N(s)\to\zeta(s)$ uniformly on every compact $K\subset\{\frac12<\sigma<1,\ t>0\}$. Consequently the Riemann hypothesis holds if and only if, for every such $K$, $T_N$ has no zeros on $K$ for all $N\ge N_0(K)$.
\end{proposition}

\begin{proof}
Uniform convergence is Lemma~\ref{lem:factor}. If $T_N\ne0$ on $K$ for large $N$, Hurwitz's theorem gives $\zeta\ne0$ on $K$ (as $\zeta\not\equiv0$). Conversely, if $\zeta\ne0$ on $K$, $|\zeta H_N|$ is bounded below on $K$ for large $N$ and the error tends to $0$.
\end{proof}

Tur\'an proposed the analogous criterion for the partial sums $X_N$; it fails because $X_N$ has zeros in $\sigma>1$ for large $N$ \cite{Mo}. The sum $T_N$ behaves differently. Its zeros with $\sigma>\frac12$ (search on $0.502\le\sigma\le1$):
\begin{center}
\begin{tabular}{lcccc}
\toprule
$N$ & $10$ & $20$ & $50$ & $100$\\
\midrule
zeros, $\sigma>\frac12$, $2<t<60$ & $1$ & $0$ & $0$ & $0$\\
first one at & $0.562+43.37i$ & $0.514+67.09i$ & $0.562+266.60i$ & $0.519+559.35i$\\
\bottomrule
\end{tabular}
\end{center}
For comparison, $X_{19}$ has $12$ zeros with $\sigma>\frac12$ and $t<60$. The frontier $t^*(N)\approx3$--$6N$ is set by the truncation of the Euler--Maclaurin terms, not by $\zeta$. On the line $T_N$ has many more sign changes than $\zeta$ ($55,73,85$ for $N=20,50,100$ and $2<t<60$, against $10$): they are the zeros of $H_N$.

\subsection{The nodal count of $C_2$}
The cross-energy $C_2(N,s)=|X_N|^2-|X_{N-1}|^2-N^{-2\sigma}=2N^{-\sigma}\sum_{n<N}n^{-\sigma}\cos(t\log\frac Nn)$ is real and not holomorphic; its zeros are curves. Write $C_2=2N^{1-2\sigma}(1-\sigma)/|1-s|^2+2\re\big(A_N(s)N^{-\bar s}\big)$ with $A_N(s)=X_{N-1}(s)-N^{1-s}/(1-s)$. Where the wave dominates, the number of sign changes on a vertical segment $T_0<t<T_1$ is $\big((T_1-T_0)\log N+\Delta_t\arg A_N\big)/\pi$, so by the argument principle it changes by $2$ each time $\sigma$ crosses a zero of $A_N$. With $N=2000$ and $10<t<60$ (full count $121$), the count is $121$ for every $\sigma\in[0.52,1.20]$ with the coefficients of $\zeta$. With the Epstein coefficients of Section~\ref{sec:epstein} it falls in steps of $2$ ($121,119,117,115,113,111,109,105$ at $\sigma=0.94,0.92,0.88,0.80,0.78,0.72,0.64,0.56$) as $\sigma$ crosses its zeros $0.938+29.98i$, $0.933+15.67i$, $0.823+44.00i$, $0.811+58.51i$, $0.635+46.76i$, $0.597+52.74i$ (Figure~\ref{fig:nodal}; at finite $N$ the steps are shifted, and the step at $0.72$ matches none of these zeros). This reads RH as the constancy in $\sigma>\frac12$ of the number of sign changes of real cosine sums.

\begin{figure}[h]
\centering
\includegraphics[width=0.78\textwidth]{CE36b_nodal.png}
\caption{Number of zeros of $C_2(N,\sigma+it)$ in $10<t<60$ as a function of $\sigma$, $N=2000$. Coefficients of $\zeta$ (blue) and of the Epstein function of $x^2+5y^2$ (red; dotted lines at its off-line zeros).}\label{fig:nodal}
\end{figure}

\subsection{The weighted trapezoid form}
Summing the trapezoid errors of $x^{-s}$ on the arcs $[k,k+1]$, whose weight is $P(x)=\{x\}(1-\{x\})\ge0$, gives an exact form of the collapse at the zeros.

\begin{proposition}\label{prop:J}
For $0<\sigma<1$,
\[
\zeta(s)=\tfrac12s(s+1)\Big(J(s)-\frac1{\lambda_s}\Big),\qquad J(s)=\int_1^\infty\{x\}(1-\{x\})\,x^{-s-2}\,dx .
\]
Hence $\zeta(s)=0$ if and only if $J(s)=1/\lambda_s$. Moreover $|J(s)|\le J(\sigma)\le\frac1{4(1+\sigma)}$, so there is no zero on $(0,1)$, where $1/\lambda_\sigma\ge4$, and none with $|s(1-s)|<4(1+\sigma)$.
\end{proposition}

\begin{proof}
For $\sigma>1$, the trapezoid rule on $[k,k+1]$ gives $\frac{f(k)+f(k+1)}2-\int_k^{k+1}f=\frac12\int_k^{k+1}Pf''$; with $f(x)=x^{-s}$ and summation over $k\ge1$, $\zeta(s)=\frac1{s-1}+\frac12+\frac{s(s+1)}2J(s)$, and both sides continue to $\sigma>-1$. Since $\frac1{s-1}+\frac12=\frac{s+1}{2(s-1)}=-\frac{s(s+1)}2\cdot\frac1{\lambda_s}$, the identity follows. The bounds use $0\le P\le\frac14$. Numerically $|J(\rho)-1/\lambda_\rho|=1.4\cdot10^{-17}$ and $2.0\cdot10^{-17}$ at the first two zeros.
\end{proof}

$J$ is the Mellin transform of a positive weight, and the condition $J=1/\lambda$ is the $\lambda$-collapse of $\CFR$ in integral form. Splitting $J$ at $x_0$, the tail $\int_{x_0}^\infty$ is of size $\lesssim x_0^{-\sigma-1}/(6t)$, negligible against $|1/\lambda|\approx t^{-2}$ once $x_0\gtrsim t^{2/3}$; there the arcs are long and the trapezoid errors are controlled. The head $\int_1^{x_0}$, $x_0\approx t^{2/3}$, contains the arcs on which $\cos(t\log x)$ oscillates faster than the integer grid. Convexity gives no sign there, and the whole question is whether this finite oscillatory integral can take the value $1/\lambda_s$ minus the tail when $\sigma>\frac12$.

\section{Discussion}\label{sec:discussion}

The results of this paper locate the difficulty in one place. The reflected cross-energy is a Hermite--Biehler pair $E_N(s)+E_N(1-s)$ whose inequality fails at the zeros of $\zeta$ and nowhere else (Proposition~\ref{prop:bridge}); its zeros off the line are transient for $\zeta$ and permanent for the two controls (Section~\ref{sec:genealogy}). The Epstein control shows that pole, functional equation, positivity and the translation law do not decide (Corollary~\ref{cor:epstein}). The Euler product does decide at every finite stage when the Dirichlet sum is cut by divisors (Theorem~\ref{thm:divisor}), and the passage to the cut by size is the convergence of partial Euler products in the strip, an equivalent of the Riemann hypothesis. The ladder (Proposition~\ref{prop:ladder}) and the correction of \cite{Ca17} (Proposition~\ref{prop:partV}) are tools that compute the zeros on the line from earlier data; Proposition~\ref{prop:osc} and Proposition~\ref{prop:rungs} show that the off-line content of these formulas is exactly $\zeta(s)\ne0$. We do not prove the Riemann hypothesis.

\section{Open notes}\label{sec:open}
\begin{enumerate}
\item \emph{Interpolating cuts.} Find weights $w(n)$ interpolating between the divisor cut and the size cut for which $|E(s)|>|E(1-s)|$ persists for $\sigma>\frac12$; product weights $\prod_pw_p(v_p(n))$ with $w_p(k+1)\le\sqrt p\,w_p(k)$ keep Theorem~\ref{thm:divisor}, size cuts do not.
\item \emph{The $1/\sqrt N$ law.} Prove that, if all zeros of $\zeta$ below $T$ are simple and on the line, every zero of $\CFR(N,\cdot)$ with $t\le T$ satisfies $|\sigma-\frac12|\le K(T)/\sqrt N$ for large $N$, and compute $K(T)$ from $|\zeta'(\rho)|$ and the collision geometry of Proposition~\ref{prop:mech}.
\item \emph{Genealogy of the Epstein zeros.} Trace back in $N$ the permanent off-line zeros of the Epstein $\CFR$ and find whether they are born from a collision on the line or enter from large $\sigma$.
\item \emph{Larger ladders.} Push Table~\ref{tab:ladder} to $k=200$ with $300$-digit arithmetic and measure how the bracket width scales with $n$ and $k$.
\end{enumerate}

\section*{Data and code}
\sloppy Python scripts (NumPy, mpmath, Matplotlib) in the ancillary file: \texttt{gen.py} (genealogy of the zeros of $\CFR$ for $\zeta$ and the Davenport--Heilbronn coefficients, Table~\ref{tab:gen}); \texttt{fam.py} (Table~\ref{tab:fam}); \texttt{epstein.py} (Table~\ref{tab:epzeros}); \texttt{ep\_gen.py} (Table~\ref{tab:eprot} and the Epstein $\CFR$); \texttt{mult.py} (Theorem~\ref{thm:divisor}, numerical comparison); \texttt{ladder.py} (Table~\ref{tab:ladder}); the remaining checks are short scripts recorded in \texttt{NOTES\_C2FR\_genealogy.md}.

\section*{Use of AI assistance}
The cross-energy and the research programme of this series are the author's. Claude (Anthropic) was used as a research and writing aid: to derive and check proofs, to write and run the Python computations, to test statements against controls, to search the literature, and to draft and edit text and figures. The author checked all results and is responsible for the content.

\end{document}